\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={The Riemann Hypothesis for Binary and Ternary Hamming Symmetrizations},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, Hamming codes, simplex codes, Blaschke products, simple zeros}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\ii}{\mathrm i}
\newcommand{\prop}{\mathrel{\propto}}
\title{The Riemann Hypothesis for Binary\\
and Ternary Hamming Symmetrizations}
\author{Christopher D. Long}
\date{December 6, 2026}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\begin{abstract}
We prove Duursma's analogue of the Riemann hypothesis for the
MacWilliams-invariant symmetrizations of binary and ternary Hamming
codes of redundancy at least three. For both field sizes $q=2,3$,
all zeta zeros are simple and lie on $|T|=q^{-1/2}$.
This completes Chinen's Hamming theorem. Apart from the binary
case of redundancy three, which factors explicitly, a second difference
shows that the reversed simplex polynomial has no zeros in the closed
unit disk. A finite Blaschke product then gives simplicity.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, Hamming codes, simplex codes, Blaschke products, simple zeros.\par}

\section{The two remaining field sizes}
For a linear code $C$ of length $n$ over $\mathbb F_q$, write
$W_C=\sum_{c\in C}x^{n-\mathrm{wt}(c)}y^{\mathrm{wt}(c)}$.
If $k=\dim C$, the MacWilliams identity makes
\[
 \widetilde W_C=\frac{W_C+q^{k-n/2}W_{C^\perp}}{1+q^{k-n/2}}
\]
invariant under $(x,y)\mapsto (x+(q-1)y,x-y)/\sqrt q$.
For a normalized homogeneous form $W=x^n+\sum_{j=\delta}^n
A_jx^{n-j}y^j$, $A_\delta\ne0$, we use Duursma's zeta polynomial
\cite{du}, determined in degree at most $n-\delta$ by
\begin{equation}\label{def}
 [T^{n-\delta}]\frac{P_W(T)}{(1-T)(1-qT)}
 (xT+y(1-T))^n=\frac{W(x,y)-x^n}{q-1}.
\end{equation}
Duursma's analogue of the Riemann hypothesis for self-dual codes
\cite[Definition~4.1]{duRH} places every zero of $P_W$ on $|T|=q^{-1/2}$.
Under $T=q^{-s}$ this is the image of the line
$\operatorname{Re}s=1/2$ on which the classical Riemann hypothesis
places the nontrivial zeros of $\zeta(s)$. Here we ask for this
property (RH) of the invariant average $\widetilde W_C$.
The individual Hamming and simplex enumerators need not be invariant.

\begin{theorem}\label{th}
Let $q\in\{2,3\}$ and $r\ge3$. For $C=\operatorname{Ham}(r,q)$,
of length $n=(q^r-1)/(q-1)$ and dimension $n-r$, all $n-4$ zeros
of $P_{\widetilde W_C}$ are simple and lie on $|T|=q^{-1/2}$.
\end{theorem}

Chinen proved RH for $r\ge3$, $q\ge4$, and treated $r=2$ by his MDS
result \cite[Theorems 4 and 5]{chinen}. The general argument there
requires a coefficient inequality which fails for $q=2,3$.
The binary cases $r=3,4$ were already treated, the latter in
Appendix B of the journal version. See also the discussion following
Theorem 4.1 in \cite{later}. Theorem~\ref{th} therefore completes
RH for the Hamming symmetrizations. Our assertion about simplicity is
restricted to the range of the theorem. The averaging in $\widetilde W_C$
is essential to the formulation.

\section{From a simplex polynomial to a circle problem}
The parity-check matrix of $C$ contains one representative of each
projective point in $\mathbb F_q^r$. The complement of a hyperplane
has $d=q^{r-1}$ points, so the dual simplex code has just one nonzero
weight $d$. Set
\[
 m=n-d-1=(d-q)/(q-1),\qquad s=d-3,\qquad
 p_0(T)=\sum_{j=0}^m a_j T^j.
\]
Up to a positive constant, its zeta polynomial is $p_0$, where
\begin{equation}\label{aj}
 a_j=\binom{d+j-1}{j}-q\binom{d+j-2}{j-1}
 =\frac{m+1-j}{m+1}\binom{d+j-2}{j}.
\end{equation}
Indeed \eqref{def} for the simplex enumerator gives the truncation of
$(1-qT)(1-T)^{-d}$ through degree $n-d$, whose last coefficient
vanishes. The binomial with lower index $-1$ is zero.
Put $p(z)=p_0(z/\sqrt q)$ and $p^*(z)=z^mp(1/z)$. Then
\begin{equation}\label{split}
 P_{\widetilde W_C}(z/\sqrt q)\ \prop\ p^*(z)+z^s p(z),
\end{equation}
where $\prop$ suppresses a nonzero constant.
For the precise normalization see \cite[Proposition 4.4 and
equation (4.5), preprint numbering]{chinen}. In that formula the
simplex term is $T^{d-3}p_0(T)$ and the dual term is
$q^{n/2+1-d}T^m p_0(1/(qT))$. Their scale factors after substitution
are both $q^{-s/2}$. Equivalently one can start with the dual code in
the symmetrization, which gives the same normalized form.

Suppose all roots $\alpha_j$ of $p$ are strictly inside the disk.
Since the roots are closed under conjugation,
\[
 B(z)=z^s\frac{p(z)}{p^*(z)}
     =z^s\prod_{j=1}^m\frac{z-\alpha_j}{1-\overline{\alpha_j}z}
\]
has modulus less than one there. Thus \eqref{split} has no interior
zero. Its right side is reciprocal of degree $m+s=n-4$ with nonzero
constant term, ruling out exterior zeros too. On the circle,
\[
 \frac{d}{d\theta}\arg B(e^{\ii\theta})
 =s+\sum_{j=1}^m\frac{1-|\alpha_j|^2}{|e^{\ii\theta}-\alpha_j|^2}>0.
\]
Because $p^*$ has no circle zeros, each solution of $B=-1$ is simple.
For $(q,r)=(2,3)$ strict containment fails, but the right side of
\eqref{split} is $(1+z)(1+\sqrt2z+z^2)$, with three distinct unit roots.

\section{A second difference of the reversed polynomial}
It remains to prove strict containment in every other case. Write
$D=qm+q-2$, $c=q^{-1/2}$ and use falling factorials $t^{\underline i}$.
Reversing \eqref{aj} gives
\[
 f(z)=\frac{p^*(z)}{[z^m]p(z)}
      =\sum_{i=0}^m (i+1)c^iu_i z^i,\qquad
 u_i=q^i\frac{m^{\underline i}}{D^{\underline i}}.
\]
Here $u_0=1$ and $0<u_i\le1$, since the ratio at step $i$ is
$q(m-i+1)/(D-i+1)\le1$ by $(q-1)i\ge1$. The coefficients resemble
those of $(1-cz)^{-2}$, suggesting the correction
\[
 (1-cz)^2 f(z)=1+\sum_{i=1}^{m+2}e_i z^i.
\]
It suffices to have $\sum |e_i|<1$, for then $f$ is zero-free on
the closed disk. The first coefficient is $e_1=-2c(q-2)/D$. Subtracting
twice the preceding coefficient times $c$ and adding $c^2$ times its
predecessor gives, for $2\le i\le m+2$,
\begin{align}
 e_i&=\frac{c^i u_{i-2}N_i}{(D-i+2)(D-i+1)},\label{diff}\\
 N_i&=(q-1)^2i^3-\{3q(q-1)m+4q^2-5q+1\}i+q(q+1)(m+1).\notag
\end{align}
Taking the two missing coefficients of $f$ as zero gives the same formula
at the upper end. Both denominator factors are positive in the cases
under consideration.

\paragraph{The binary tail.}
Here $e_1=0$, $N_i=(i-1)(i^2+i-6m-6)$ and the denominator in
\eqref{diff} is at least $m(m-1)$. Summing geometric derivatives gives
\begin{align*}
 \sum |e_i| &\le
 \frac{6(m+1)\sum_{i\ge2}(i-1)c^i+\sum_{i\ge2}(i^3-i)c^i}{m(m-1)}\\
 &=\frac{6(m+1)c^2/(1-c)^2+6c^2/(1-c)^4}{m(m-1)}
 <\frac{300m+3975}{8m(m-1)},
\end{align*}
using $c<5/7$. The last function decreases for $m>1$ and is
$22575/30256$ at $m=62$, covering $r\ge7$.

\paragraph{The ternary tail.}
Now $N_i=4i^3-(18m+22)i+12m+12$ and the denominator is at least
$2m(2m+1)$. For $S_j=\sum_{i\ge2}i^j(3/5)^i$ we have
$(S_0,S_1,S_3)=(9/10,63/20,3501/40)$. Since $c<3/5$,
\begin{align*}
 \sum |e_i|&\le\frac{2c}{3m+1}
 +\frac{m(18S_1+12S_0)+4S_3+22S_1+12S_0}{2m(2m+1)}\\
 &<\frac{6}{5(3m+1)}+\frac{675m+4302}{20m(2m+1)}.
\end{align*}
This decreases for $m>0$ and equals $122931/242372$ at $m=39$,
covering $r\ge5$.

\paragraph{Five short sums.}
For clarity, the following table gives integer ceilings of $1000$ times
the rational bound obtained with $b=5/7$ or $3/5$, respectively.
Each entry can be reproduced by starting at $u_0=1$, multiplying by
$q(m-i+1)/(D-i+1)$ at step $i$, and evaluating
\[
 \left\lceil1000\left(\frac{2b(q-2)}{D}
 +\sum_{i=2}^{m+2}
 \frac{b^i u_{i-2}|N_i|}{(D-i+2)(D-i+1)}\right)\right\rceil .
\]
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(q,r)$ & $(2,4)$ & $(2,5)$ & $(2,6)$ & $(3,3)$ & $(3,4)$\\
$m$ & 6 & 14 & 30 & 3 & 12\\
Ceiling & 681 & 379 & 220 & 673 & 284\\
\bottomrule
\end{tabular}
\end{center}
All five ceilings are below $1000$. This proves strict containment in
the remaining cases and completes the proof of Theorem~\ref{th}.

\clearpage
\paragraph{Reproducibility.}
The exact fractions, coefficient identity and sample reconstructions
from \eqref{def} can be checked with \path{verify_hamming_rh.py}
in \path{research/further-conjectures} of \cite{code}.
\paragraph{AI assistance.}
Under the direction of Christopher D. Long, OpenAI ChatGPT and Codex
assisted in developing the arguments, writing the manuscript and verification
programs, and checking the mathematics, computations and references.

\end{document}